\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newcommand{\pubdate}{4 December 2026}
\newcommand{\paperdoi}{10.5281/zenodo.24803197}
\newcommand{\mergeddoi}{10.5281/zenodo.24803196}

\hypersetup{pdftitle={Sorting networks on 13 inputs need 45 comparators},
  pdfauthor={Tejasvi Singh Tomar}}

\title{Sorting networks on 13 inputs need 45 comparators}
\author{Tejasvi Singh Tomar}

\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}
\date{\pubdate}

\begin{document}

\maketitle

\noindent\textbf{Notice.} This paper has been merged into the paper \emph{Sorting networks on 13 to 20 inputs need 45, 50, 55, 60, 66, 71, 76 and 81 comparators}, version~6~\cite{P6} (\href{https://doi.org/\mergeddoi}{doi:\mergeddoi}), which supersedes it. Every result of version~6 of this paper (\href{https://doi.org/10.5281/zenodo.24523931}{doi:10.5281/zenodo.24523931}) is proved there. Theorem~1.1, $S(13)=45$, Theorem~1.2, $P(2,N)=\lceil\log_2 F(N)\rceil$ for $3\le N\le32$, and Corollary~1.3 keep their numbers, and so do Sections~2 to~12 and their numbered statements. Its Section~13, its Section~14 and its appendices on the Lean proofs and on the checks of $P(2,N)$ are Sections~35.1, 36 and~34.1 and Appendix~B of~\cite{P6}.

The certificate and verifier~\cite{Supp}, the kernel-checked Lean proof~\cite{LeanKernel} and the programs, logs, independent checks and Lean proofs of the computation of $P(2,N)$~\cite{SuppTwo} stay as archived; the README files of the last number results, sections and tables as in the paper on $S(13)\ge44$, and Appendix~F of~\cite{P6} gives the correspondence. The table below shows where each numbered item of this paper appears in~\cite{P6}. Versions~1 to~6 of this paper stay available on Zenodo; version~6 is \href{https://doi.org/10.5281/zenodo.24523931}{doi:10.5281/zenodo.24523931}.

\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.5\textwidth}@{}}
\toprule
in this paper & in~\cite{P6}\\
\midrule
Theorems~1.1 ($S(13)=45$) and~1.2, Corollary~1.3 & the same numbers\\
Section~1 & Section~1, the introduction of the combined paper\\
Sections~2 to~12, with their numbered statements and displayed equations & the same numbers\\
Tables~1 to~6 & Tables~2, 3, 4, 18, 14 and~23\\
Section~13 (trusted components and cross-checks) & Section~35.1\\
Section~14 (consequences for larger networks) & Section~36\\
Appendix~A (proofs in Lean) & Section~34.1\\
Appendix~B (the checks of the computation of $P(2,N)$) & Appendix~B\\
Appendix~C (numbering of the paper on $S(13)\ge44$) & Appendix~F\\
\bottomrule
\end{tabular}
\end{center}

{\raggedright\noindent This notice is version~7 of this paper (\href{https://doi.org/\paperdoi}{doi:\paperdoi}; all versions,
\href{https://doi.org/10.5281/zenodo.23504358}{doi:10.5281/zenodo.23504358}). The text is under CC BY 4.0.\par}

\end{document}